\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,microtype,indentfirst}
\usepackage[paper=a4paper,textwidth=15cm,textheight=24.13cm,centering]{geometry}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F_p}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\om}{\omega}
\newcommand{\Om}{\Omega}
\newcommand{\K}{\overline{\mathbb F_p}}
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathbb E}
\newcommand{\abs}[1]{\left|#1\right|}
\hypersetup{pdftitle={Vanishing density of ambiguity supports in finite Gabor phase retrieval},
pdfauthor={Ziming Wang}}
\title{\bfseries\Large Vanishing density of ambiguity supports\\
in finite Gabor phase retrieval}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\markboth{\normalfont\small\scshape Ziming Wang}
{\normalfont\small\scshape Ambiguity supports in Gabor phase retrieval}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
Let $s(d)$ be the minimum number of nonzero ambiguity coefficients of a window for which all $d^2$
Gabor magnitudes determine each complex signal up to phase. We prove that $s(d)/d^2$ tends to zero
along a sequence of cyclic groups if and only if the order divided by its largest prime divisor
tends to infinity. This answers the asymptotic density question arising from Bartusel's problem
\cite{Bar} on the minimum support size. For each fixed integer $h\ge2$ we obtain
$s(h^a)\lesssim_h(h^a)^{2-0.10342}$. We also show that $s(pq)$ has order $pq^2$ for primes $p,q$
with $q\ge p^5$.
\end{abstract}
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
For a complex signal $f$ and a window $g$ on the cyclic group $\Z_d=\Z/d\Z$, write $q_d=e^{2\pi
i/d}$ and define
$$
 V_g f(k,l)=\sum_{x\in\Z_d} f(x)\overline{g(x-k)}q_d^{-lx},\quad
 A_{f,g}=V_g f,\quad \Om_g=\supp A_{g,g}.
$$
We say that $g$ allows phase retrieval if for every pair of signals $f,h$ the equality $|V_g
f|=|V_g h|$ implies $h=\eta f$ for some $|\eta|=1$. The data consist of all $d^2$ magnitudes.
Fourier inversion of their squares recovers the values of $A_{f,f}$ on $\Om_g$. Thus a window with
$\Om_g=\Z_d^2$ allows phase retrieval, as proved by Bojarovska and Flinth \cite{BF}. How far can we
reduce the support of $A_{g,g}$ while retaining uniqueness for every signal?

Bartusel \cite{Bar} gave a sufficient condition in terms of two strips. In our notation it suffices
that $\Om_g$ contain $(I\times\Z_d)\cup(\Z_d\times I)$, where $I=\{-a,\ldots,a\}$ and $a>(d-1)/3$.
For prime $d$ one may take $a>(d-1)/4$. At the smallest permitted widths, these sets occupy
asymptotic fractions $8/9$ and $3/4$ of the plane, respectively. The construction of windows
realizing prescribed sets of samples is a separate problem. In the closing discussion Bartusel
asked for constructions in high dimensions and for a sharp lower bound on the required support
size. We consider
$$
 s(d)=\min\{|\Om_g|:g\text{ allows phase retrieval on }\Z_d\},\quad F(d)=s(d)/d^2.
$$
There is also an interpretation in terms of the rank of the Gram matrix of the rank-one projectors
associated with a Gabor system. For a unit window this rank equals $|\Om_g|$ by Goldberger, Kang
and Okoudjou \cite{GKO}. Here the minimization is restricted to windows allowing phase retrieval.

The bounds $s(d)^2-s(d)\ge d(d^2-1)$ and $s(p)\ge p^{11/6}/100$ for primes $p$ were obtained in
\cite[Theorem~1.3]{Wang}. Neither bound precludes $F(d)$ tending to zero even along the primes. We
prove a lower bound involving each prime divisor,
$$
                 s(d)\ge dp/2\quad\text{whenever }p\mid d,\ p\text{ prime}.
$$
The proof starts with a pair of vectors in prime dimension. If their cross-ambiguity function has
fewer than $p^2/2$ nonzero entries, its support misses a line. The main difficulty is to find this
line in the original support after reduction at a prime above $p$. We use the rank of a matrix of
translates to find a direction and compare the valuations in parallel columns by interpolation and
a moment estimate.

To obtain upper bounds, write $d=mb$ and split the window into $b$ vectors of length $m$. By giving
one of these vectors full ambiguity support, we can recover all diagonal blocks of the outer
product of the signal. For the other blocks it suffices to distinguish a matrix of rank one from
the zero matrix. We do this with a small set of rows and columns supplied by pairs of point masses
and pairs of characters. A point mass paired with a character can fill an entire plane. We limit
the displacements of such pairs by placing the two families on a set $X$ and a reflected translate
of $X$. This requires many representations of each difference in $X-X$ and few elements in $X+X$.

\subsection{Main results}
For $d\ge2$ write $P^+(d)$ for the largest prime divisor of $d$.
\begin{theorem}\label{th:criterion}
For any sequence of integers $d_j\ge2$,
\begin{equation}\label{eq:criterion}
 F(d_j)\longrightarrow0
 \quad\Longleftrightarrow\quad
 d_j/P^+(d_j)\longrightarrow\infty .
\end{equation}
In particular, $s(d_j)=o(d_j^2)$ whenever the sequence is strictly increasing and $d_j\mid d_{j+1}$
for every $j$.
\end{theorem}

Set $L_x=\log(2x)$ for $x\ge1$ and
\begin{equation}\label{eq:exponents}
 \delta=1-\frac{\log2}{\log(1+\sqrt2)},\quad
 \kappa=\frac{\delta}{1+5\delta},\quad
 \lambda=\frac{3/2+4\delta}{1+5\delta}.
\end{equation}
Thus $\delta=0.213560\ldots$ and $\kappa=0.103278\ldots$.
\begin{theorem}\label{th:upper}
For all integers $m,b\ge2$,
\begin{equation}\label{eq:upper}
 F(mb)\lesssim \frac{L_m^{2/3}}{m^{1/3}}
      +\left(\frac{(mL_m)^{2/3}}{b}\right)^\delta L_b^{3/2}.
\end{equation}
If $m=p$ is a prime, then
\begin{equation}\label{eq:prime}
 F(pb)\le \frac{(2+\mathbf1_{\{p\mid b\}})(p-1)+1}{p^2}
                 +C b^{-\delta} L_b^{3/2-\delta}.
\end{equation}
Here $C$ and the implicit constant are absolute.
\end{theorem}
\begin{corollary}\label{th:powers}
For each fixed integer $h\ge2$ and all integers $a\ge1$,
$$
             F(h^a)\lesssim_h (h^a)^{-\kappa}L_{h^a}^{\lambda}.
$$
For primes $p,q$ with $q\ge p^5$ one has
$$
                 \frac1{2p}\le F(pq)\lesssim\frac1p.
$$
\end{corollary}
Thus $s(pq)$ has order $pq^2$ in this range. In particular, if $p$ is fixed and $q$ tends to
infinity through the primes, the density stays bounded away from zero. Also $F(p^2)\to0$ as
$p\to\infty$, by \eqref{eq:upper} with $m=b=p$. Section~\ref{sec:refinement} gives a further
estimate $F(h^a)\lesssim_h(h^a)^{-0.10342}$ by using a different set of digits. The results leave
the exact values of $s(d)$ in general and the optimal rate of decay on prime powers undetermined.

\subsection{Organization}
Section~\ref{sec:blocks} reduces recovery to detecting rank-one matrices in each block and
constructs small sets of rows and columns for this purpose. Section~\ref{sec:add} chooses the block
indices and proves Theorem~\ref{th:upper}. Sections~\ref{sec:prime} and \ref{sec:div} give the
lower bound for prime divisors. Section~\ref{sec:finish} deduces Theorem~\ref{th:criterion} and
Corollary~\ref{th:powers} and discusses the choice of the additive construction.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item Sums and norms use counting measure. On $\Z_n$ write
$\widehat u(l)=\sum_xu(x)q_n^{-lx}$. A column of the ambiguity array has fixed first coordinate
$k$, and a row has fixed second coordinate $l$.
\item We write $B\lesssim D$ if $B\le C D$ with an absolute constant,
and indicate dependence on other parameters by subscripts. All logarithms are natural.
\item For sets in an abelian group, $X\pm Y=\{x\pm y:x\in X,\ y\in Y\}$.
We identify a residue with its representative from $0$ to $n-1$ when an integer representative is
needed.
\end{itemize}

\section{Detecting rank-one matrices in blocks}\label{sec:blocks}
\subsection{The cyclic decomposition}
For a matrix $M$ on $\C^n$ define
$$
 \A_M(k,l)=\sum_{x\in\Z_n}M_{x,x-k}q_n^{-lx}.
$$
In particular $\A_{uv^*}=A_{u,v}$. A direct expansion gives
\begin{equation}\label{eq:amb}
 \sum_{r,s}|V_g f(r,s)|^2q_n^{-lr+ks}
      =n A_{f,f}(k,l)\overline{A_{g,g}(k,l)} .
\end{equation}
Indeed the sum over $s$ forces the two signal indices to differ by $k$, and the change $y=x-r$ then
separates the two sums. In particular, the data determine $A_{f,f}$ on $\Om_g$. For a window with
full ambiguity support $\Om_g=\Z_n^2$ we recover $ff^*$ by Fourier inversion on each diagonal.

For a unit window the projectors in the introduction are $P_{r,s}=g_{r,s}g_{r,s}^*$, where
$g_{r,s}(x)=q_n^{sx}g(x-r)$. Replacing $ff^*$ by $M$ in the expansion of \eqref{eq:amb} amounts to
replacing the input $|V_gf(r,s)|^2$ by $\tr(P_{r,s}M)$ and the output factor $A_{f,f}$ by $\A_M$.
Both Fourier transforms are invertible, so the linear map $M\mapsto(\tr(P_{r,s}M))_{r,s}$ has rank
$|\Om_g|$, which is the rank of the Gram matrix of the projectors.

By \eqref{eq:amb}, $|V_g f|=|V_g h|$ if and only if $\A_{ff^*-hh^*}$ vanishes on $\Om_g$. For each
$k,l$ the polynomial $A_{g,g}(k,l)$ in the real and imaginary parts of $g$ is nonzero as a
polynomial. Its monomials $g(x)\overline{g(x-k)}$ are independent, since the change from real and
imaginary parts to $g(x),\overline{g(x)}$ is invertible over $\C$. The product of these finitely
many polynomials is nonzero, so full ambiguity support is attainable.

We say a set $E\subseteq\Z_n^2$ detects rank one if $A_{u,v}|_E=0$ implies $u=0$ or $v=0$.
Translating $E$ in the first coordinate preserves this property, since translating $v$ shifts the
first argument of $A_{u,v}$. We recall the rank-one obstruction of \cite[Section~6.1]{Wang}. If $g$
allows phase retrieval, then $\Om_g$ detects rank one. Otherwise some nonzero $M=uv^*$ would
satisfy $\A_M|_{\Om_g}=0$. The identity $\A_{M^*}(k,l)=q_n^{-lk}\overline{\A_M(-k,-l)}$ shows that
$\Om_g=-\Om_g$ and $M^*$ also has this property. At least one of the two Hermitian parts of $M$ is
nonzero. It has rank at most two and trace zero since $(0,0)\in\Om_g$. Its spectral decomposition
gives $ff^*-hh^*$ for orthogonal nonzero $f,h$, contradicting \eqref{eq:amb}.

In dimension $d=mb$ write $x=j+bi$ with $j\in\Z_b$, $i\in\Z_m$. For $w\in\Z_b$ let $j'$ represent
$j-w$ modulo $b$ and write $\sigma_j=(j-w-j')/b\in\{0,-1\}$. Set $M^{jj'}_{i,i'}=M_{j+bi,j'+bi'}$.
Expanding the sum in $j$ gives
\begin{equation}\label{eq:blocks}
 \A_M(bk+w,l+mt)
 =\sum_{j=0}^{b-1} q_b^{-tj}q_d^{-lj}
                    \A_{M^{jj'}}(k-\sigma_j,l)
\end{equation}
for $k,l\in\Z_m$ and $t\in\Z_b$. Indeed $x-bk-w=j'+b(i-k+\sigma_j)$ and
$q_d^{-(l+mt)(j+bi)}=q_b^{-tj}q_d^{-lj}q_m^{-li}$. The carry $\sigma_j$ allows this identity to
hold without a coprimality condition on $b,m$.

\begin{lemma}\label{le:blocks}
Fix $a_j\in\C^m$, allowing zero vectors, and write
$$
 E_w=\bigcup_j\{(k,l):A_{a_j,a_{j'}}(k-\sigma_j,l)\ne0\}.
$$
If $E_0=\Z_m^2$ and $E_w$ detects rank one for each $w\ne0$, there are scalars $z_j\ne0$ such that
$g(j+bi)=z_j a_j(i)$ allows phase retrieval and
\begin{equation}\label{eq:count}
                  \frac{|\Om_g|}{d^2}=\frac1b\sum_w\frac{|E_w|}{m^2}.
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:blocks} to $gg^*$. The monomials $z_j\overline{z_{j'}}$ for distinct $j$ are
independent by the same invertible change of variables as for \eqref{eq:amb}. For $(k,l)\in E_w$
the right hand side is therefore a nonzero polynomial for each $t$. Multiply the finitely many
polynomials together with all the $z_j$. This product is nonzero in the polynomial ring over $\C$
and cannot vanish at every real assignment of the real and imaginary parts. Choose an assignment at
which it is nonzero. For $(k,l)\notin E_w$ all the terms in \eqref{eq:blocks} vanish for every $t$.
This proves \eqref{eq:count}.

For $M=ff^*-hh^*$ with $\A_M|_{\Om_g}=0$, invert \eqref{eq:blocks} in $t$ at each $(k,l)\in E_w$.
When $w=0$ this gives $M^{jj}=0$ for all $j$, by Fourier inversion on each diagonal of the block.
Thus the signal blocks satisfy $h_j=\eta_j f_j$, $|\eta_j|=1$, with $\eta_j=1$ allowed when
$f_j=h_j=0$. The off-diagonal blocks are $(1-\eta_j\overline{\eta_{j'}})f_jf_{j'}^*$, each of rank
at most one. For $w\ne0$ inversion gives $\A_{M^{jj'}}(k-\sigma_j,l)=0$ on $E_w$. The translate
$E_w-(\sigma_j,0)$ detects rank one, forcing all these blocks to vanish. Hence $ff^*=hh^*$, as
required.
\end{proof}

\subsection{Sparse sets of rows and columns}
\begin{lemma}\label{le:detect}
For sufficiently large $m$, set $K=\lceil(mL_m)^{1/3}\rceil$. There are $D,B\subseteq\Z_m$ with
$|D|\le K$, $|B|\le8K$ such that for every $\tau\in\Z_m$ the set
\begin{equation}\label{eq:cross}
 ((D-D+\tau)\times\Z_m)\ \cup\ (\Z_m\times(B-B))
\end{equation}
detects rank one.
\end{lemma}
\begin{proof}
Let $R=4K$, $s=R^2$ and $B=\{0,\ldots,R-1\}\cup\{R,2R,\ldots,R^2\}$. Then $B-B$ contains $[0,s]$
since the differences from $jR$ to the first interval cover $[(j-1)R+1,jR]$. We take $m$ large
enough that $s<m$.

Choose $K$ independent uniform residues $d_j$ in $\Z_m$. There is a choice with
\begin{equation}\label{eq:bias}
              \max_{r\ne0}\abs{\sum_j q_m^{r d_j}}^2
                          \le16K\log m .
\end{equation}
Indeed, each real or imaginary part at frequency $r\ne0$ is a sum of independent mean-zero
variables in $[-1,1]$. For each such variable $X$, convexity gives $\E e^{tX}\le\cosh t\le
e^{t^2/2}$. Optimizing the exponential bound for the sum and its negative gives probability at most
$2m^{-4}$ of absolute value greater than $\sqrt{8K\log m}$. Summing over the two parts and $r$
proves \eqref{eq:bias}. Let $D$ consist of the distinct values of the $d_j$, retaining repetitions
in \eqref{eq:bias}.

Suppose $u,v$ are nonzero and $A_{u,v}$ vanishes on \eqref{eq:cross}. Write $U=\supp u$ and
$V=\supp v$. Transforming in $k$ gives $\widehat u(r+l)\overline{\widehat v(r)}=0$ for all $r$ and
$0\le l\le s$. By fixing $r$ with $\widehat v(r)\ne0$ we get $s+1$ consecutive zeros of $\widehat
u$. The Fourier matrix for consecutive frequencies and distinct time indices has maximal rank by
the Vandermonde determinant, so $|U|\ge s+2$. Fixing $r+l$ with $\widehat u(r+l)\ne0$ gives $|V|\ge
s+2$.

Inversion in $l$ on the columns of \eqref{eq:cross} shows that $U-V$ misses $D-D+\tau$. On the
other hand the number
$$
           \sum_{i,j}\#\{(x,y)\in U\times V:x-y=d_i-d_j+\tau\}
$$
has constant Fourier contribution $K^2|U||V|/m$. The remaining contribution has absolute value at
most
$$
 \frac{16K\log m}m
 \sum_r |\widehat{\mathbf1_U}(r)\widehat{\mathbf1_V}(r)|
 \le 16K\log m\sqrt{|U||V|}
$$
by \eqref{eq:bias} and Parseval. The total is positive since $\sqrt{|U||V|}>16K^2\ge16m\log m/K$, a
contradiction.
\end{proof}

\subsection{A prime block}
In prime dimension we can use a single row and a single column. We recall the prime Fourier minor
argument in \cite[Lemma~1.3 and Theorem~1.1]{Tao}. For distinct $a_i\in\{0,\ldots,p-1\}$, $1\le
i\le h$, the quotient of $\det(Z_j^{a_i})$ by $\prod_{j>i}(Z_j-Z_i)$ is an integer polynomial.
Expanding at $Z_j=1$ and retaining the lowest total degree gives its value there as
$$
 \det\left(\binom{a_i}{j-1}\right)_{i,j=1}^h
       =\frac{\prod_{j>i}(a_j-a_i)}{\prod_{i=0}^{h-1}i!}.
$$
Here the lowest possible total degree is $0+1+\cdots+(h-1)$ since repeated exponents in the
determinant expansion give equal columns. The numerator and denominator are prime to $p$. Reduction
in $\Z[q_p]/(q_p-1)\simeq\F$ sends each $p$th root to one, so the quotient remains nonzero at any
tuple of these roots. For distinct roots the Vandermonde factor is nonzero as well. A vector
supported on $h$ points cannot therefore have $h$ Fourier zeros unless it vanishes. This proves
\begin{equation}\label{eq:tao}
             |\supp u|+|\supp\widehat u|\ge p+1
                    \quad(0\ne u\in\C^p).
\end{equation}
If $A_{u,v}$ vanishes on one full row and one full column, then the time supports of $u,v$ are
disjoint up to a translation and the same holds for their frequency supports. Adding the two
support bounds contradicts \eqref{eq:tao} unless $u=0$ or $v=0$.

\section{The construction}\label{sec:add}
\subsection{A difference set with few sums}
The next estimate combines the simplex of Hennecart, Robert and Yudin \cite[Section~3]{HRY} with
the projection and covering argument of Ruzsa \cite[Section 5]{Ruzsa}. We give the details to
specify the logarithmic factor and to allow every modulus.

\begin{lemma}\label{le:sum}
For every integer $M\ge2$ there is $T\subseteq\Z_M$ with
$$
        T-T=\Z_M,\quad |T+T|\lesssim M^{1-\delta}L_M^{3/2-\delta}.
$$
\end{lemma}
\begin{proof}
For an even integer $n$ set
$$
  S_n=\{x\in\Z_{\ge0}^n:\sum_i x_i\le n/2\},\quad
  c=2\log(1+\sqrt2).
$$
Every nonnegative vector of total weight at most $n$ splits into two of weight at most $n/2$, by
distributing its unit entries successively between the two vectors. Counting weak compositions with
a slack coordinate gives $|S_n+S_n|=\binom{2n}n\lesssim4^n/\sqrt n$. We show that $|S_n-S_n|\gtrsim
e^{cn}/n$. Count vectors for which the positive and negative parts each sum to $n/2$, with $i$
positive and $j$ negative coordinates. The number is
$$
  \frac{n!}{i!j!(n-i-j)!}
    \binom{n/2-1}{i-1}\binom{n/2-1}{j-1}.
$$
Let $a=1/(2+\sqrt2)$ and take $|i-an|,|j-an|\le\sqrt n$. Stirling's formula bounds this count below
by a constant times $n^{-2}\exp(nG(i/n,j/n))$, where, with $H(t)=-t\log t-(1-t)\log(1-t)$,
$$
 G(x,y)=-x\log x-y\log y-(1-x-y)\log(1-x-y)
                +\tfrac12 H(2x)+\tfrac12 H(2y).
$$
Indeed replacing $\binom{n/2-1}{i-1}$ by $\binom{n/2}i$ costs the factor $2i/n$, bounded below in
this range, and likewise for $j$. Since
$$
 G_x(x,y)=\log\frac{(1-x-y)(1-2x)}{2x^2},
 \quad G_y(x,y)=G_x(y,x),
$$
both derivatives vanish at $(a,a)$ and $G(a,a)=2H(2a)+2a\log 2=c$. The second derivatives are
bounded nearby, so on this square $nG=nc+O(1)$. Thus each count is $\gtrsim e^{cn}/n^2$ and there
are $\gtrsim n$ disjoint choices of $(i,j)$.

For $M$ sufficiently large choose $n$ even with $cn=\log M+\log\log M+O(1)$, increasing the
absolute constant so that $|S_n-S_n|\ge M$. Choose $M$ distinct vectors from the difference set.
For $\theta$ uniform on $[0,M)^n$ define $\pi(x)=\lfloor\theta\cdot x\rfloor\bmod M$. For distinct
chosen vectors $x,y$, a collision implies $\operatorname{dist}(\theta\cdot(x-y),M\Z)<1$.
Conditional on all coordinates except one for which $x_i-y_i\ne0$, this scalar product is uniform
modulo $M$. Indeed multiplication by a nonzero integer preserves uniform measure on the circle
$\mathbb R/M\Z$. Thus each collision has probability at most $2/M$. The expected number of ordered
collisions, including the diagonal, is at most $3M$. Cauchy's inequality gives an image of size at
least $M/3$ for some $\theta$. For $U=\pi(S_n)$ the possible carry of one gives
$$
 \pi(S_n-S_n)\subseteq (U-U)+\{0,-1\},\quad
 U+U\subseteq \pi(S_n+S_n)+\{0,-1\}.
$$
Hence $|U-U|\ge M/6$ and $|U+U|\le 2\binom{2n}n$.

Take $k=\lceil4\sqrt{\log M}\rceil$. Some set $V$ of at most $k$ shifts makes $(U-U)+V$ miss at
most $M(5/6)^k$ residues, by choosing $k$ independent uniform shifts and averaging. Each point now
has probability at most $(5/6)^k$ of being missed by one random shift of $(U-U)+V$. Taking $k$ such
shifts independently yields a set $W$ for which $(U-U)+V+W$ misses at most $M(5/6)^{k^2}<1$
residues. Thus $T=U+(V\cup(-W))$ has full difference set and
$$
                |T+T|\lesssim L_M\,4^n/\sqrt n
                    \lesssim M^{1-\delta}L_M^{3/2-\delta}.
$$
Bounded $M$ are covered by taking the whole group.
\end{proof}

\subsection{Placement of the blocks}
Let $X\subseteq\Z_b$ have $|X+X|<b/2$. Choose $t\notin X+X$, set $Y=t-X$ and take $j_0\notin X\cup
Y$. This is possible because $X\cap Y=\varnothing$ and $|X|\le|X+X|$ for nonempty $X$. The set of
exceptional displacements
$$
 \mathcal E=(X-Y)\cup(Y-X)\cup\{\pm(j_0-j):j\in X\cup Y\}\cup\{0\}
$$
has size at most $6|X+X|+1$. In Lemma~\ref{le:blocks} choose $a_{j_0}$ with full ambiguity support,
and define
\begin{equation}\label{eq:labels}
 a_j(i)=
 \begin{cases}
   \mathbf 1_{\{i=r_j\}}, &j\in X,\\
   q_m^{r_j i},&j\in Y,\\
   0,&j\notin X\cup Y\cup\{j_0\}.
 \end{cases}
\end{equation}
Here $r_j\in\Z_m$ are labels to be chosen. We have $E_0=\Z_m^2$. For $j,j'\in X$ the contribution
to $E_w$ is exactly the column $k=r_j-r_{j'}+\sigma_j$. For $j,j'\in Y$ it is the row
$l=r_j-r_{j'}$, independently of the carry. These statements follow by substituting into
\eqref{eq:blocks}. For $w\notin\mathcal E$ these are the only contributions.

Suppose first that $m=p$ is prime. Use Lemma~\ref{le:sum} with $M=b$ and $X=T$, taking $b$ large
enough that $|X+X|<b/2$. Choose all labels zero, except that if $p\nmid b$ take $r_j=-j/b$ in $\F$
for $j\in X$ using the representative $0\le j<b$. In this latter case $r_j-r_{j'}+\sigma_j=-w/b$ in
$\F$ for every pair from $X$. Since $X-X=Y-Y=\Z_b$, every $E_w$ contains one full row and one full
column and hence detects rank one. Outside $\mathcal E$ we have at most $1+\mathbf1_{\{p\mid b\}}$
columns and one row. The union of $c$ columns and one row has $c(p-1)+p$ points. On $\mathcal E$
use $|E_w|\le p^2$. Equation~\eqref{eq:count} now gives \eqref{eq:prime}. For bounded $b$ increase
$C$.

\subsection{Representations of a displacement}
We now work with arbitrary $m$ and the sets of Lemma~\ref{le:detect}. Bounded $m$ cause no
restriction in \eqref{eq:upper} since $F\le1$. Define
$$
 M=\left\lfloor\frac{b}{20000K^2 L_b}\right\rfloor,\quad
 H=\lfloor b/M\rfloor \quad(M\ge1).
$$
We may suppose $M$ exceeds any fixed absolute threshold, since otherwise $(mL_m)^{2/3}L_b/b$ is
bounded below by a positive constant and \eqref{eq:upper} follows by increasing its constant.

Take $T$ from Lemma~\ref{le:sum}, represented in $[0,M-1]$, and set
$$
             X=T+M\{0,\ldots,H-1\}\subseteq[0,b-1].
$$
Each residue of $T+T$ modulo $M$ has at most two representatives among the integer sums. The outer
indices have $2H-1$ possible sums. Since $H\le b/M$, we obtain
\begin{equation}\label{eq:cost}
               |X+X|\lesssim b M^{-\delta}L_M^{3/2-\delta}.
\end{equation}
For $M$ sufficiently large we can use the placement \eqref{eq:labels}.

Fix $w\ne0$ in $\Z_b$ and choose a representative $z$ with $|z|\le b/2$. There are $x,x'\in T$ with
$x-x'\equiv z\bmod M$. Then $u=(z-x+x')/M$ satisfies $|u|\le H/2+3/2$. As $H\ge 9$, at least
$H-|u|\ge H/3$ pairs $(j,j')=(x+Mr,x'+Mr')$ in $X^2$ have $r-r'=u$ and thus $j-j'=z$ as integers.
All these pairs have the same carry. Each index occurs at most once as a first entry and once as a
second entry, and the two entries are distinct. Selecting a pair and deleting every pair meeting it
removes at most three pairs. We obtain at least $H/9$ disjoint pairs. Their images $(t-j',t-j)$ in
$Y^2$ are disjoint pairs of the same displacement modulo $b$. Their carries need not agree because
the row supplied by two characters is independent of the carry. This also handles $2w=0$ in $\Z_b$.

Choose the labels independently and uniformly from $D$ on $X$ and from $B$ on $Y$. For the selected
pairs in $X^2$ the probability of missing a prescribed ordered pair of labels is at most
$\exp(-H/(9|D|^2))$. For the selected pairs in $Y^2$ the bound is $\exp(-H/(9|B|^2))$. The sum of
these bounds over all label pairs and displacements is at most
$$
              65 b K^2\exp(-H/(576K^2))<1,
$$
since $H\ge20000K^2 L_b-1$ and $K^2\le b$. Fix labels realizing every pair at each nonzero
displacement. Thus each such $E_w$ contains \eqref{eq:cross} for the common carry $\tau$ of the
selected pairs from $X$. Lemmas~\ref{le:detect} and \ref{le:blocks} prove phase retrieval.

For $w\notin\mathcal E$ allow both carries for the columns. Then $|E_w|\le
m(2|D-D|+|B-B|)\le66mK^2$. From \eqref{eq:count} and \eqref{eq:cost}, using $M\gtrsim b/(K^2L_b)$
and $L_M\le L_b$, we deduce
$$
 F(mb)\lesssim K^2/m+M^{-\delta} L_M^{3/2-\delta}+1/b
       \lesssim L_m^{2/3}m^{-1/3}+
          \left(\frac{(mL_m)^{2/3}}b\right)^\delta L_b^{3/2}.
$$
This completes the proof of Theorem~\ref{th:upper}.
\hfill$\square$

\section{Small ambiguity supports in prime dimension}\label{sec:prime}
\subsection{Reduction of the translate matrix}
We prove the following statement for two vectors, which may coincide. It will be important in
Section~\ref{sec:div} that no symmetry of the support is required.
\begin{proposition}\label{pr:line}
Let $p$ be an odd prime and let $u_0,v_0$ be nonzero vectors on $\F$. If $|\supp
A_{u_0,v_0}|<p^2/2$, some affine line in $\F^2$ misses this support.
\end{proposition}
\begin{proof}
Write $\om=q_p$, $W_{k,l}g(x)=\om^{lx}g(x-k)$, and work with $A(k,l)=h^\top W_{k,l}g$, initially
$g=u_0$, $h=\overline{v_0}$. Thus $A(k,l)=\om^{kl}A_{u_0,v_0}(-k,-l)$. Let $\Om=\supp A$ and
$n=|\Om|<p^2/2$. We may replace $g,h$ by two vectors over a number field with the same support
$\Om$ of the array. Indeed impose $A(k,l)=0$ off $\Om$ and $Y\prod_{\Om}A(k,l)=1$ using one extra
variable $Y$. The equations generate a proper ideal over $\mathbb Q(\om)$ because a complex
solution exists. A maximal ideal containing it has residue field finite over $\mathbb Q(\om)$ by
the Nullstellensatz \cite[Tag 00FV]{Stacks}. This gives the desired solution in a number field. We
need only preserve the support, so $g,h$ in this system can be independent variables even when
$u_0=v_0$.

Include $\om,\sqrt p$ in the field, and choose a valuation $\nu$ above $p$ normalized by
$\nu(\pi)=1$ for $\pi=\om-1$. Such a valuation comes from a localization of the integral closure of
$\Z_{(p)}$ in this finite separable extension of $\mathbb Q$ \cite[Tag 09E8]{Stacks}. The residue
field has characteristic $p$, so $\om$ reduces to one. Since $(\om^j-1)/\pi$ reduces to $j$ for
$1\le j<p$, the identity $p=\prod_{j=1}^{p-1}(1-\om^j)$ gives $\nu(p)=p-1$. The normalized
valuation can have fractional values. Take $\nu(0)=+\infty$ and embed the residue field in
$K_0=\K$. Divide $h$ by an entry of $A$ of least valuation, so that $\min\nu(A)=0$. Write $f$ for
the reduction of $A$, also viewed as a polynomial of degree at most $p-1$ in each variable on the
grid. It is nonzero, with support in $\Om$.

The matrix with entries $h^\top W_xW_y g$, $x,y\in\F^2$, has rank at most $p$. Since $W_x
W_y=\om^{-x_1y_2}W_{x+y}$, its entries are integral and reduce to $f(x+y)$. All minors of order
$p+1$ still vanish, even if the two factors of the original matrix are not integral. Thus the
translates of $f$ span a space of dimension at most $p$. This dimension equals the dimension of the
space of all partial derivatives of $f$, including order zero. Indeed the coefficients in $y$ of
$f(x+y)$ are those derivatives divided by factorials, and interpolation on the grid recovers all
the coefficients.

Let $D=\deg f$ be the total degree. We now write $x,y$ for the two scalar variables of $f$. In any
monomial order, a leading monomial $x^iy^j$ gives $(i+1)(j+1)$ independent derivatives by their
distinct leading terms. Applying this to a graded order gives $D\le p-1$. A polynomial of degree
$D$ has at most $pD$ zeros on the grid. In fact if $t=\deg_y f$, the coefficient of $y^t$ has at
most $D-t$ roots in $x$, and every other column has at most $t$ zeros. Thus $pD\ge p^2-n>p^2/2$.
Since $D<p$, invertible linear changes over $K_0$ preserve the derivative dimension and all degrees
remain below $p$ in each variable.

\begin{lemma}\label{le:top}
The highest homogeneous part of $f$ is a scalar multiple of $L^D$ for a linear form $L$ defined
over $\F$. In any linear coordinate system with $x=L$ one has $\deg_y f\le(p-1)/2$.
\end{lemma}
\begin{proof}
Let $r_j$ be the dimension of the derivatives of order $j$ of the top form $f_D$. Their sum is at
most $p$, by taking leading homogeneous parts in the derivatives of $f$. We have $r_j=r_{D-j}$ by
the rank of the pairing of differential operators of orders $j,D-j$ applied to $f_D$. The pairing
between forms of degree $D-j$ and operators of that order is nondegenerate since $D<p$. Let $I$ be
the ideal of differential operators with constant coefficients killing $f_D$. Its homogeneous
component $I_j$ satisfies $\dim I_j=j+1-r_j$. If $I_j\ne0$, multiplication of a basis with distinct
leading monomials by the two variables gives at least $\dim I_j+1$ different leading monomials in
$I_{j+1}$. Thus $r_{j+1}\le r_j$ once that component is nonzero. If $r_1=2$, symmetry and this
monotonicity give $r_j\ge2$ for $1\le j<D$, so the sum is at least $2D>p$. Thus some nonzero
first-order directional derivative kills $f_D$. Taking this direction as a coordinate axis and
using $D<p$ shows that $f_D=cL^D$ over $K_0$.

Choose coordinates $x=L,y$ and suppose $t=\deg_y f>p/2$. Among terms $x^iy^j$ with $j>0$ minimize
$\rho=(D-i)/j$, breaking ties by the smallest $j$. Then $1<\rho\le D/t<2$, so $j\ge2$. Use the
monomial order of weights $(1,\rho)$, breaking ties by the larger $x$ exponent. The $D+1$ pure $x$
derivatives have pure $x$ leading terms. The derivatives of orders $(a,b)$ with $0\le a\le i$,
$1\le b<j$ have distinct leading terms proportional to $x^{i-a}y^{j-b}$. Hence
$$
 p\ge D+1+(i+1)(j-1)\ge D+i+j\ge D+D/\rho\ge D+t,
$$
a contradiction. Here the middle comparisons use $i(j-2)\ge0$ and $i+j=D/\rho+i(1-1/\rho)$. This
proves the bound for $t$.

If $L$ is not proportional to a form over $\F$, take as $y$ the linear form with coefficients the
$p$th powers of those of $L$. The forms are independent and on the grid $y=x^p$, with $p^2$
distinct values of $x$, since an $\F$-rational kernel vector of $L$ would force $L$ to be a scalar
multiple of a form over $\F$. Substitution in $f$ gives a nonzero polynomial since all exponents
$i+pj$ are distinct. If $t=(p-1)/2$, the leading coefficient in $y$ is constant by the leading
monomial bound $(i+1)(t+1)\le p$ in lexicographic order with $y$ first. Thus in all cases the
degree after substitution is at most $p(p-1)/2$, using $i\le p-1$ for $j\le(p-3)/2$. This
contradicts the $p^2-n>p^2/2$ zeros. Absorbing a scalar gives the required $L$.
\end{proof}

We may send the level lines of $L$ to columns of fixed first coordinate. Indeed the operators
$$
 C_a g(x)=\om^{ax^2/2}g(x),\quad
 \mathcal Fg(y)=p^{-1/2}\sum_x\om^{-xy}g(x)
$$
satisfy the identities
$$
 C_aW_{k,l}C_a^{-1}=\om^{-ak^2/2}W_{k,l+ak},\quad
 \mathcal F W_{k,l}\mathcal F^{-1}=\om^{kl} W_{l,-k},
$$
as follows by substitution. Here $1/2$ is taken in $\F$. For a nonvertical slope $a$, the
composition $\mathcal F C_{-a}$ sends that direction to the vertical one. Replacing $g,h$ by
$Ug,U^{-\top}h$ for the appropriate composition leaves all reductions unchanged up to this
reindexing. By Lemma~\ref{le:top} every column with nonzero reduction contains at least $(p+1)/2$
support points. At least one column must therefore have zero reduction.

\subsection{An inequality for column valuations}
If a column of $A$ is empty we have the desired line, since both the coordinate change and the
passage from $A_{u_0,v_0}$ to $A$ preserve affine lines. Suppose henceforth that every column of
$A$ is occupied. Let $B_i$ be the size of column $i$ of $\Om$, and $a_i=\min_l\nu A(i,l)$. Thus
$\min_i a_i=0<a_*=\max_i a_i<\infty$. Choose a scalar $\alpha_i$ of valuation $a_i$ and denote by
$P_i$ the polynomial of degree $t_i<p$ representing the reduction of $A(i,l)/\alpha_i$ on $\F$.
Since $P_i\ne0$ we have $t_i\ge p-B_i$.

\begin{lemma}\label{le:shifts}
If at least $d$ shifts $s$ satisfy $a_{i+s}+a_{j-s}-a_i-a_j>d-1$, where $1\le d\le p$, then
$t_i+t_j\le p-1-d$. In particular
\begin{equation}\label{eq:pair}
 B_i+B_j\le p+1\ \Longrightarrow\
 a_i+a_j\ge a_l+a_{i+j-l}\quad(l\in\F).
\end{equation}
\end{lemma}
\begin{proof}
Write $D_i(x)=p h(x)g(x-i)=\sum_l A(i,l)\om^{-lx}$. Regroup the four factors in
$D_i(x)D_j(x+s)=D_{j-s}(x)D_{i+s}(x+s)$. Taking the coefficient at frequency $r$ and dividing by
$\alpha_i\alpha_j$ gives
$$
 \nu\left(\sum_l\frac{A(i,r-l)}{\alpha_i}
                  \frac{A(j,l)}{\alpha_j}\om^{-ls}\right)
       \ge a_{j-s}+a_{i+s}-a_i-a_j.
$$
Set $Y(a)=(\om^a-1)/\pi$, which reduces to $a$. Throughout this proof $l,s$ are residues, and $l$
in a binomial coefficient denotes the representative between $0$ and $p-1$. Expand
$\om^{-ls}=(1+\pi Y(-s))^l$, taking $0\le l<p$. Terms of order at least $d$ have valuation at least
$d$. Interpolate the lower degree terms at the $d$ specified shifts. The nodes have unit
differences, so each coefficient has valuation greater than $d-1$. Divide the coefficient of degree
$k<d$ by $\pi^k$ and reduce to get
$$
             \sum_l \binom lk P_i(r-l)P_j(l)=0
                    \quad(r\in\F,\ 0\le k<d).
$$
If $t_i+t_j\ge p-1$, take $k=0$ and extract the coefficient of $r^{t_i+t_j-p+1}$. The degree in $r$
is below $p$. Only the highest terms can contribute to $l^{p-1}$ at this power of $r$. Summing
kills the lower powers and multiplies this coefficient by $-1$, so the result is nonzero since
$\binom{t_i}{p-1-t_j}\ne0$. For $p-d\le t_i+t_j\le p-2$ take $k=p-1-t_i-t_j$. The summand then has
degree $p-1$ in $l$ with nonzero leading coefficient, again impossible. If $B_i+B_j\le p+1$, then
$t_i+t_j\ge p-1$. Even a single shift with a positive gain would contradict the bound at $d=1$,
which proves \eqref{eq:pair}.
\end{proof}

We use the Cauchy--Davenport inequality $|S+T|\ge\min(p,|S|+|T|-1)$ for nonempty subsets of $\F$.
For $|S|+|T|>p$ intersect $S$ with any translate of $-T$. Otherwise, if $S+T$ lies in a set $E$ of
size $|S|+|T|-2$, the polynomial $\prod_{z\in E}(x+y-z)$ vanishes on $S\times T$. Reduction by the
monic vanishing polynomials in the two variables gives the zero polynomial by interpolation. Yet
this leaves the coefficient of $x^{|S|-1}y^{|T|-1}$ unchanged since the reduction lowers total
degree. That coefficient is a nonzero binomial coefficient.

\begin{lemma}\label{le:majority}
The set $H=\{i:a_i=a_*\}$ has size greater than $p/2$.
\end{lemma}
\begin{proof}
Suppose $k=|H|\le p/2$. Order the columns by increasing $a_i$, breaking ties by decreasing $B_i$.
Independently let $b_1\le\cdots\le b_p$ list the sizes $B_i$ in increasing order. For a column
$i\notin H$ at position $v$ in the valuation order, let $u$ be the last position of the same
valuation. Let $S$ be the indices at positions $v$ through $u$ and $T=\{j:B_i+B_j\le p+1\}$.
Equation~\eqref{eq:pair} gives $S+T-H\subseteq\{l:a_l\le a_i\}$ since $B_l\le B_i$ for $l\in S$. In
fact, for $l\in S$, $j\in T$ and $h\in H$ we have $a_{l+j-h}\le a_i+a_j-a_*\le a_i$. There are
$u<p$ indices of valuation at most $a_i$. If $T\ne\varnothing$, the sumset bound gives $u\ge
u-v+1+|T|+k-2$. Thus $|T|\le v+1-k$ if $T\ne\varnothing$. The first size beyond the indices allowed
in $T$ gives, also for $T=\varnothing$,
$$
                 B_i+b_{\max(1,v+2-k)}\ge p+2 .
$$
For $k=1$ summing over $1\le v\le p-1$ gives $2n\ge(p-1)(p+2)+2b_1$. For $k\ge2$, the second
indices in this sum, taken up to $v=p-k$, are $1$ repeated $k-1$ times followed by
$2,\ldots,p+2-2k$. Thus
$$
 2n\ge(p-k)(p+2)+\sum_{i\in H} B_i+
          \sum_{j=p+3-2k}^p b_j-(k-2)b_1.
$$
The first $k-1$ columns in the valuation order each have size at least $p+2-b_1$. Adjoining any
other $k-1$ columns shows that the largest $2k-2$ sizes sum to at least $(k-1)(p+2)$. Since the
columns of $H$ contribute at least $kb_1$, this again gives $2n\ge(p-1)(p+2)+2b_1>p^2$, a
contradiction.
\end{proof}

\subsection{A moment bound and the maximum level}
For $z\in\F^2$ set $G_z(x)=A(x)h^\top W_x^{-1}W_zg$. The Weyl expansion $gh^\top=p^{-1}\sum_y(h^\top
W_y^{-1}g)W_y$ follows from $\tr(W_y^{-1}W_{y'})=p\mathbf 1_{\{y=y'\}}$. It gives
$$
 G_z(x)=\frac1p\sum_y(h^\top W_y^{-1}g)(h^\top W_yW_zg)
                     \om^{x_2y_1-x_1y_2}.
$$
Indeed insertion of the expansion between $W_x$ and $W_x^{-1}$ uses $W_x W_y
W_x^{-1}=\om^{x_2y_1-x_1y_2}W_y$. Both factors in the sum are entries of $A$ times powers of $\om$,
and so have nonnegative valuation. For every $a,b\in\F$, orthogonality gives
$$
 \nu\left(\sum_{x\in\F^2}\om^{ax_1+bx_2}G_z(x)\right)\ge\nu(p^2/p)=p-1.
$$
This estimate uses the unnormalized transform. For a monomial $X_1^iX_2^j$ evaluated at
$(Y(x_1),Y(x_2))$, expansion gives a sum of characters with integer coefficients divided by
$\pi^{i+j}$. Hence for every polynomial $P$ over the valuation ring,
\begin{equation}\label{eq:mom}
 \nu\left(\sum_x P(Y(x_1),Y(x_2))G_z(x)\right)
                  \ge p-1-\deg P.
\end{equation}
Also $G_z(x)$ equals $A(x)A(z-x)$ times a phase reducing to one.

Write $E=\F\setminus H$, $r=|E|/p$, $\sigma=1-2r$, $v=a_*/p$, $c_i=v-a_i/p$ and
$$
 u=\min_{j\in H}B_j/p,\quad e_j=B_j/p-u\quad(j\in H),\quad
 \Delta=\frac1p\sum_{j\in H}e_j,\quad
 w=\frac1p\sum_i\min(c_i,\sigma).
$$
By Lemma~\ref{le:majority}, $0<r<1/2$. Fix $j_0\in H$ with $B_{j_0}=pu$. For each $i\in E$ there
are at least $p\sigma$ shifts sending $i,j_0$ to two elements of $H$. The gain in valuation is
$pc_i$. Lemma~\ref{le:shifts} with $d=\min(p\sigma,\lceil pc_i\rceil)$ gives
\begin{equation}\label{eq:gain}
        t_i\le pu-1-\min(p\sigma,\lceil pc_i\rceil).
\end{equation}
In particular $B_i\ge p(1-u)+1+p\min(c_i,\sigma)$ for $i\in E$. Adding these bounds to $\sum_{j\in
H}B_j=p^2((1-r)u+\Delta)$ and dropping the positive term $r/p$ after normalization gives
\begin{equation}\label{eq:base}
        1/2>n/p^2\ge r+\sigma u+w+\Delta .
\end{equation}
In particular $u<1/2$ since $r+\sigma/2=1/2$.

For $z\in\F$ define $W(z)=\{l:c_l+c_{z-l}\ge v\}=\{l:a_l+a_{z-l}\le a_*\}$. Take $i$ with $a_i=0$
and $z=i+j_0$. Then
\begin{equation}\label{eq:support}
                         |W(z)|/p\ge1-u-v.
\end{equation}
To see this, choose points of minimum valuation in columns $i,j_0$ and denote their sum by $Z$. At
the chosen point in column $j_0$, $G_Z$ has valuation $a_*$. All points of valuation at most $a_*$
are in columns of $W(z)$, with at most $pu$ such points in column $j_0$. In \eqref{eq:mom} take
linear factors in the first variable to remove all other columns of $W(z)$ and linear factors in
the second to remove the other points of valuation at most $a_*$ in column $j_0$. Each factor is a
unit at the chosen point. The valuation of the sum is exactly $a_*$ and the degree is at most
$|W(z)|+pu-2$. Thus $a_*\ge p+1-|W(z)|-pu$, which implies \eqref{eq:support}.

If $v>\sigma$, we show $2w\ge(1-2u)\sigma$, contradicting \eqref{eq:base}. For $v\le u$ sum
$\min(c_l,\sigma)+\min(c_{z-l},\sigma)\ge\sigma$ over $W(z)$ and apply \eqref{eq:support}. If $v>u$
let $s=v-u$ and $W'=\{l:c_l+c_{z-l}\ge s\}$. Outside $W'$ the valuation gain for $i,j_0$ exceeds
$pu$. There are fewer than $pu$ such shifts, since otherwise Lemma~\ref{le:shifts} with $d=pu$ and
$t_{j_0}\ge p-pu$ would give $t_i<0$. Thus $|W'|/p\ge1-u$. Summing the truncated pair weights
$\min(c_l,\sigma)+\min(c_{z-l},\sigma)$ over $W'$ gives $2w\ge(1-u)\sigma$ when $s\ge\sigma$. For
$s<\sigma$ use the lower bound $s$ on $W'$ and $\sigma$ on $W(z)\subseteq W'$ to obtain
$$
 2w\ge(1-u)s+(1-u-v)(\sigma-s)
        =(1-2u)\sigma+s(v-\sigma).
$$

\subsection{Averaging over the maximum level}
It remains to treat $v\le\sigma$. Here $w=p^{-1}\sum_l c_l$. Choose $i$ with $a_i=0$ and $t_i$
maximal among these columns. By \eqref{eq:gain}, $t_i\le p(u-v)-1$, so $v<u<1/2$. For $z\in\F$ let
$S(z)=W(z)\cap E$ and $m(z)=|S(z)|/p$. For $j\in H$ with $t_j>t_i$ we show that
\begin{equation}\label{eq:orient}
             v\ge t_j/p-m(i+j)\ge1-u-e_j-m(i+j).
\end{equation}

Fix $z=i+j$. Apply \eqref{eq:mom} to $G_{(z,b)}$ with
$$
             P(X_1,X_2)=X_2^{p-t_j}
                  \prod_{k\in S(z)\setminus\{i\}}(X_1-Y(k)).
$$
The surviving terms have valuation at least $a_*$. Indeed the columns outside $W(z)$ have larger
valuation, and the columns in $H\cap W(z)$ pair with columns of valuation zero. Column $i$ pairs
with $j$. Divide by $\alpha_i\alpha_j$ and reduce. The contribution of $l\in H\cap W(z)$ is a
constant independent of $b$ times
$$
                 \sum_{y\in\F} y^{p-t_j} P_l(y) P_{z-l}(b-y),
$$
of degree at most $t_i$ in $b$ by our choice of $i$. The scalar from
$\alpha_l\alpha_{z-l}/(\alpha_i\alpha_j)$ is a unit, and the phase multiplying the product of
entries of $A$ reduces to one for every $b$. For column $i$ we obtain a unit multiple of $\sum_y
y^{p-t_j} P_i(y)P_j(b-y)$. Its coefficient at $b^{t_i+1}$ is nonzero. In that coefficient the
highest power of $y$ is $p-t_j+t_i+t_j-t_i-1=p-1$, with nonzero binomial factor
$\binom{t_j}{t_i+1}$. Summation in $y$ kills all the lower powers and multiplies this coefficient
by $-1$. The product of the first coordinate factors in $P$ is a unit at $i$. The total reduced
polynomial in $b$ is therefore nonzero, with degree less than $p$. For some $b$ the sum in
\eqref{eq:mom} has valuation exactly $a_*$. The degree $p-t_j+|S(z)|-1$ now gives
\eqref{eq:orient}.

Let $y=1-u-v>0$. Since $t_{j_0}\ge p(1-u)>t_i$, \eqref{eq:orient} yields $y\le m(i+j_0)\le r$. For
all $j\in H$ we have
$$
                         vy\le v m(i+j)+e_j .
$$
For $t_j>t_i$ this follows from \eqref{eq:orient} and $v<1$. Otherwise $e_j\ge1-t_i/p-u>1-2u+v>v$.
Moreover
$$
       v m(z)\le w+\frac1p\sum_{l\in E}c_{z-l}
$$
by summing $c_l+c_{z-l}\ge v$ on $S(z)$. Sum both bounds over $j\in H$ at $z=i+j$ and divide by
$p$. Each inner sum in $j$ of $c_{i+j-l}$ is at most $pw$, whence
$$
 (1-r)vy\le(1-r)w+\frac1{p^2}\sum_{l\in E}\sum_{j\in H}c_{i+j-l}+\Delta
            \le w+\Delta.
$$

Consequently \eqref{eq:base} gives
$$
 \tfrac12>r+\sigma u+(1-r)y(1-y-u).
$$
The right side is affine in $u$ for fixed $r,y$, and $(1-y)/2\le u\le1/2$. At $u=(1-y)/2$ the
excess over $1/2$ is $y(r-(1-r)y)/2\ge0$. At $u=1/2$ it is $(1-r)y(1/2-y)\ge0$. This contradiction
proves Proposition~\ref{pr:line}.
\end{proof}

\section{The lower bound from a prime divisor}\label{sec:div}
\subsection{Two vectors in the prime block}
\begin{proposition}\label{pr:div}
For every prime divisor $p$ of $d$ one has $s(d)\ge dp/2$.
\end{proposition}
\begin{proof}
For $p=2$ we need $|\Om_g|\ge d$. This follows from
$$
 \sum_{k,l}|A_{g,g}(k,l)|^2=d\|g\|_2^4,\quad
 |A_{g,g}(k,l)|\le\|g\|_2^2
$$
by Parseval and Cauchy's inequality. Assume henceforth that $p$ is odd.

For each direction $D$ in $\F^2$ let $U_D$ represent the change of coordinates taking it to the
vertical direction. The conjugation formulas in Section~\ref{sec:prime} transport $\supp A_{v,w}$
to $\supp A_{U_Dv,U_Dw}$ by this linear map, since $U_D^{-\top}\bar w=\overline{U_D w}$. Use $I$
for the vertical direction and $\mathcal F C_{-a}$ for slope $a$. Write $s_D(v)=|\supp U_Dv|$ for
$v\ne0$. Distinct directions satisfy
\begin{equation}\label{eq:distinct}
                       s_D(v)+s_{D'}(v)\ge p+1 .
\end{equation}
Indeed for the vertical and any other direction this follows from \eqref{eq:tao}. For two
nonvertical directions the change is $\mathcal F C_c\mathcal F^{-1}$ with $c\ne0$. Completing the
square gives entries proportional to $\om^{-(x-y)^2/(2c)}$, with nonzero constant by unitarity. Up
to diagonal factors and a permutation this is a Fourier matrix, proving \eqref{eq:distinct}. Assign
$v$ the direction $D$ if $s_D(v)\le p/2$. There is at most one such direction.

For nonzero $v,w$ fix $D$ and write $s=s_D(v)$, $t=s_D(w)$. The number $R$ of lines parallel to $D$
meeting $\supp A_{v,w}$ is the number of differences of the two transformed supports, by inversion
on each column. Hence $R\ge\min(p,s+t-1)$. Every occupied column contains at least $p+1$ minus the
size of the corresponding intersection of the supports, by \eqref{eq:tao}. Indeed the time vector
in the column at $k$ has support $\supp U_Dv\cap(k+\supp U_D w)$. This intersection has size at
most $\min(s,t)$, and the sizes sum to $st$. In particular,
$$
 |\supp A_{v,w}|\ge R(p+1)-st.
$$
If $s+t\le p+1$, this gives at least $ps+(t-1)(p+1-s)\ge ps$, and also at least $pt$. When $|\supp
A_{v,w}|<p^2/2$, Proposition~\ref{pr:line} supplies a direction with $R<p$, hence $s+t\le p$. Both
vectors must then have that assigned direction.

If $v$ has an assigned direction of size $s$, then $|\supp A_{v,w}|\ge ps$ for every nonzero $w$.
For $s+t>p+1$ this uses $R=p$ and $p(p+1)-st\ge p(p+1-s)>ps$. When both vectors have different
assigned directions of sizes at most $s_0$, take the basis of the larger of the two sizes, say $s$.
Then $t\ge p+1-s$ by \eqref{eq:distinct}. Thus $R=p$ and $|\supp A_{v,w}|\ge p(p+1-s_0)$.

\subsection{The projection to the prime block}
Write $d=pb$, allowing $b=1$, and let $g$ allow phase retrieval. Use \eqref{eq:blocks} with $m=p$ and
$a_j(i)=g(j+bi)$. Let $N$ be the number of nonzero blocks. Define $E_w$ as in
Lemma~\ref{le:blocks}. The projection of $\Om_g$ to the triples $(w,k,l)$ is precisely
$\{(w,k,l):(k,l)\in E_w\}$ by inversion in $t$. For each such triple the right side of
\eqref{eq:blocks} is the Fourier transform of a nonzero vector $a$ supported on at most $N$ points
of $\Z_b$. Since $b\|a\|_2^2=\|\widehat a\|_2^2\le|\supp\widehat a|\,N\|a\|_2^2$, at least $b/N$
frequencies survive. Thus
\begin{equation}\label{eq:proj}
                    |\Om_g|\ge \frac bN\sum_w |E_w|.
\end{equation}
Every $E_w$ meets every affine line in the prime plane. Otherwise take a pair of vectors with
cross-ambiguity support equal to the missing line. Such a pair exists by transforming to a column
and using coordinate vectors with the specified difference. Place these vectors in blocks $w$ and
$0$ of two signals with no other nonzero blocks. Their only pair has zero carry, so
\eqref{eq:blocks} gives a rank-one matrix undetected by $\Om_g$, a contradiction.

If some nonzero block has no assigned direction, pair it with all $N$ nonzero blocks. At the $N$
distinct displacements, $E_w$ has size at least $p^2/2$, which suffices by \eqref{eq:proj}. If all
nonzero blocks have the same assigned direction, each of the $p$ parallel lines meets each $E_w$.
Every nonempty contribution on such a line contains at least $p+1-\lfloor p/2\rfloor$ points by the
column estimate, because a carry translates the lines without changing their direction. Thus
$|E_w|\ge p^2/2$ for each of the $b$ displacements, and $b\ge N$.

Otherwise let $s_0$ be the largest assigned support size. Pairing a block attaining it with all
nonzero blocks gives at least $N$ displacements with $|E_w|\ge ps_0$. Pairing a block from a
smallest direction class with those outside that class gives at least $N/2$ displacements with
$|E_w|\ge p(p+1-s_0)$. Count the first $ps_0$ points at each displacement meeting the lower
threshold and the additional points at each displacement meeting the higher threshold. This yields
$$
              \sum_w|E_w|\ge Nps_0+(N/2)p(p+1-2s_0)\ge Np^2/2.
$$
Combining each of the three bounds with \eqref{eq:proj} gives $|\Om_g|\ge (b/N)Np^2/2=dp/2$.
\end{proof}

\section{Sequences of dimensions}\label{sec:finish}
\subsection{Proof of Theorem~\ref{th:criterion}}
Proposition~\ref{pr:div} gives $F(d)\ge P^+(d)/(2d)$, proving necessity. Suppose
$d/P^+(d)\to\infty$ along the sequence. If $P^+(d)\ge\sqrt d$, take $m=d/P^+(d)$. Otherwise
multiply prime factors in succession, counted with multiplicity, until the product first reaches
$d^{1/3}$. If the product is at most $d^{2/3}$, take $m$ to be the smaller of this product and the
complementary factor. If the product exceeds $d^{2/3}$, its last prime factor lies between
$d^{1/3}$ and $\sqrt d$, and we use that prime for $m$. Thus $d=mb$ with $m\to\infty$ and $b\ge m$.
Both terms of \eqref{eq:upper} tend to zero, since the second is bounded by
$b^{-\delta/3}L_b^{3/2+2\delta/3}$. On a strictly increasing divisibility chain the number of prime
factors with multiplicity increases at each step, so $d/P^+(d)$ tends to infinity. This proves
\eqref{eq:criterion}.
\hfill$\square$

\subsection{Proof of Corollary~\ref{th:powers}}
For $d=h^a$ with $a$ sufficiently large, set $\rho=(5/2+2\delta)/(1+5\delta)$ and choose $m$ to be the largest power of $h$ at
most $d^{3\kappa}L_d^{-\rho}$. Since $0<3\kappa<1/2$, we have $2\le m\le\sqrt d$. Since
$h^{-1}d^{3\kappa}L_d^{-\rho}<m\le d^{3\kappa}L_d^{-\rho}$, with $b=d/m$ in \eqref{eq:upper} the
first term is $\lesssim_h d^{-\kappa}L_d^{(2+\rho)/3}$. For the second term we have
$(mL_m)^{2/3}/b=m^{5/3}L_m^{2/3}/d\le d^{5\kappa-1}L_d^{(2-5\rho)/3}$, so this term is at most
$$
           d^{-\delta(1-5\kappa)}L_d^{3/2+(2-5\rho)\delta/3}.
$$
Here $\delta(1-5\kappa)=\kappa$ and both logarithmic exponents are $\lambda$. Bounded $a$ are
covered by enlarging the constant depending on $h$. For primes $p,q$ with $q\ge p^5$ use
\eqref{eq:prime} with $b=q$. Since $(1+\sqrt2)^4>2^5$ gives $\delta>1/5$, the error term is
$\lesssim q^{-1/5}\le1/p$. Proposition~\ref{pr:div} with prime divisor $q$ gives the lower bound.
\hfill$\square$

\subsection{A refinement using a finite alphabet}\label{sec:refinement}
The exponent in Lemma~\ref{le:sum} comes from the integer simplex. We record how an improvement in
the sum--difference ratio changes the bounds. Suppose a fixed finite set $V$ of integer vectors has
$D=|V-V|>1$ and $|V+V|\le D^{1-\eta}$ with $0<\eta<1/2$. For any $M\ge2$ take the Cartesian power
$V^j$ with $j=\lceil\log M/\log D\rceil$. Its difference set has at least $M$ elements, while its
sumset has at most $(DM)^{1-\eta}$ elements. The projection and the two coverings in
Lemma~\ref{le:sum} therefore provide
$$
 T-T=\Z_M,\quad |T+T|\lesssim_V M^{1-\eta} L_M.
$$
As $1\le 3/2-\eta$, the same proof gives \eqref{eq:upper}, \eqref{eq:prime} and the power bound of
Corollary~\ref{th:powers} with $\eta$ in place of $\delta$ throughout, including in the definitions
of $\kappa,\lambda$. The constants may depend on $V$ and $\eta$.

We verify that $\eta=0.21418$ is admissible, using the alphabet and weights of Olafson
\cite[Sections~3--5]{Olafson}. Our argument needs only the estimates before the cyclic projection in
that work. Set
$$
 B=\{0,4,5,8,9,10\}\cup\{12,\ldots,80\},\quad
 x=\frac{8149}{10000},\quad y=\frac{42571}{50000}.
$$
Write $c(d)=\min\{a+b:a,b\in B,\ a-b=d\}$ on $B-B$ and let
$$
 P=\sum_{d\in B-B}x^{c(d)},\quad Q=\sum_{s\in B+B} y^s,\quad
 \theta_d=x^{c(d)}/P,\quad \mu=\sum_d c(d)\theta_d .
$$
For $V_n=\{a\in B^n:\sum a_i\le n\mu/2\}$, each sum of two elements has weight at most $n\mu$, so
$|V_n+V_n|y^{n\mu}\le Q^n$. For each $d>0$ take $\lfloor n\theta_d\rfloor$ copies of both $d$ and
$-d$ and fill the remaining positions with zeros. Every permutation of this list belongs to
$V_n-V_n$. Indeed, choose a minimizing pair for $d$, swap its entries for $-d$, and use $(0,0)$ for
zero. The two vectors then have equal weight, and their combined weight is at most $n\mu$. The
frequencies tend to $\theta_d$, so Stirling's formula applied to the multinomial coefficient gives
$$
 \liminf_{n\to\infty}\frac{\log|V_n-V_n|}n
 \ge-\sum_d\theta_d\log\theta_d=\log P-\mu\log x.
$$
For completeness, the numerical comparison is
$$
 3.2160395<\log P-\mu\log x<3.2160396,\quad
 2.5272243<\log Q-\mu\log y<2.5272245.
$$
To check the bounds by rational arithmetic, $B+B=B\cup\{81,\ldots,160\}$ and
$B-B=\{-80,\ldots,80\}$. The minimum $c(d)$ is $|d|$ except at $|d|=1,2,3,6,7,11$, where it is
$9,18,13,14,17,19$, respectively, by choosing the least $b\in B$ with $b+|d|\in B$. For
$t=P,Q,1/x,1/y$, set $z=(t-1)/(t+1)$ and use
$$
 0\le\log t-2\sum_{j=0}^{31}\frac{z^{2j+1}}{2j+1}
       \le\frac{2z^{65}}{65(1-z^2)}.
$$
This follows by summing the tail of the power series for $2\operatorname{arctanh}z$. Since
$2.5272245<0.78582\cdot3.2160395$, we have $\log Q-\mu\log y<(1-\eta)(\log P-\mu\log x)$. It
follows that all sufficiently large $n$ satisfy $|V_n+V_n|\le |V_n-V_n|^{1-\eta}$. Fix one such $n$
and take $V=V_n$. Finally $\eta/(1+5\eta)>0.10342$, so the logarithmic factor in the resulting
power bound can be absorbed to obtain
$$
                       F(h^a)\lesssim_h(h^a)^{-0.10342}.
$$

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}